\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{needspace}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp rational reconstruction and certified harmonic tails of determinant-weighted complex spherical moments},pdfauthor={Atsuo Sadahiro},pdfsubject={Version 2.0.0; author-approved revision}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}\newcommand{\Q}{\mathbb Q}\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\mathrm d}\newcommand{\Ga}{\operatorname{Gamma}}
\newcommand{\tr}{\operatorname{tr}}
\title{Sharp rational reconstruction and certified harmonic tails of determinant-weighted complex spherical moments}
\author{Atsuo Sadahiro}
\date{Version 2.0.0 --- 10 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For product complex spherical measure tilted by a power of the squared determinant, we characterize fixed-column-bidegree polynomial moments twisted by an integer determinant-phase character. After separating a normalization ratio, the exact scalar and conditional moment images are polynomial spaces divided by explicit rising factorials; in the scalar case a largest residual degree is omitted. We retain the sharp reconstruction and witness results of the first version and extend them to exact harmonic sectors. A mandatory falling-factorial square gives nonnegative numerator polynomials and a triangle-type vanishing rule. A covariant Gram-space isometry identifies charged sectors with balanced sectors in a higher effective dimension. In the square-integrable domain, a rectangular determinant model yields exact support and one-leg marginal energies, computable finite weighted tail bounds, and the sharp full-support decay order $L^{-(2+4k)}$, independent of charge except for polynomial termination. A Dirichlet radial projection recursion and nested degree envelopes then bound joint angular--radial residuals without enumerating high multidegrees. An archived three-column example illustrates conditional numerical improvements by exact rational and directed arithmetic. We distinguish finite representatives from square-integrable expansions, and source-conditional caps from physical sign statements. The spherical, correlation and Jacobi identities underlying the proofs are classical; priority for the combined characterization and tail certification remains open.
\end{abstract}

\noindent\textbf{Revision scope.} The fixed-multidegree results and proofs of version 1 \cite{SadahiroV1} are retained. Sections~\ref{sec:sectors}--\ref{sec:example} add the harmonic, marginal and joint-tail theory. The numerical examples are finite internal certificates, not independent peer review. This revision clarifies the direct rectangular realization throughout the finite-moment domain, the classical hypergeometric summation behind the one-leg marginal, and the hypotheses of the joint degree model.

\section{Setup and main result}
Let $p\ge2$, let $\sigma_p$ be uniform probability on the unit sphere in $\C^p$, and write $E=[e_1,\ldots,e_p]$, $D=\det E$. For real $k>-1$ set
\begin{equation}\label{eq:measure}
 \dd\mu_k=Z_p(k)^{-1}|D|^{2k}\prod_{j=1}^{p}\dd\sigma_p(e_j),
 \qquad Z_p(k)=\prod_{s=1}^{p-1}\left(\frac{s}{s+k}\right)^s.
\end{equation}
The normalization and the exact convergence domain are verified below. For $m\in\mathbb Z$ put
\[
 r=|m|/2,\quad K=k+r,\quad x=p+K,\quad R_m(k)=Z_p(K)/Z_p(k),\qquad
 \chi_m(D)=(D/|D|)^{-m}.
\]
Define the phase arbitrarily on the null set $D=0$. Write $(x)_d=\prod_{i=0}^{d-1}(x+i)$, with $(x)_0=1$, and $D_m=D^m$ if $m\ge0$, $D_m=\bar D^{-m}$ otherwise. Then $D_m\chi_m(D)=|D|^{|m|}$.

A polynomial of fixed column bidegrees $(a_j,b_j)$ is homogeneous of degrees $a_j$ and $b_j$ in the coordinates and conjugates of column $j$, separately. Its residual degree is $d_j=\min(a_j,b_j)$. We consider the linear functional $I_{k,m}(M)=\int M\chi_m(D)\,\dd\mu_k$. In the conditional version, fix $e_p=z$, $\|z\|=1$, and integrate only $e_1,\ldots,e_{p-1}$ against the density $|D|^{2k}/Z_p(k)$, denoting the moment by $C_{k,m}(M\mid z)$. The test polynomial in the conditional version involves the integrated columns; its coefficients may depend on the chosen $z$. A column phase rotation shows that the integral vanishes unless $a_j-b_j=m$ for every integrated column. We assume these matched bidegrees throughout the statements below.

\Needspace{4\baselineskip}
For the scalar case reorder columns so $d_1\le\cdots\le d_p$ (a permutation changes a twisted moment by at most its sign to the power $m$). For the conditional case retain the given order. In both cases define
\begin{equation}\label{eq:LN}
 N=\sum_{j=1}^{p-1}d_j,\qquad L(x)=\prod_{j=1}^{p-1}(x)_{d_j}.
\end{equation}
In the scalar case $N=\sum_jd_j-\max_j d_j$; in the conditional case it is the total integrated residual degree. All coefficient spaces below have fixed degrees and coefficients independent of $k$.
\begin{theorem}[Exact moment spaces]\label{thm:main}
 For scalar moments, the image of the rational-coefficient polynomial space of the prescribed column bidegrees is exactly
 \begin{equation}\label{eq:image} \{I_{k,m}(M)\}=\frac{R_m(k)}{L(x)}\Q[k]_{\le N}.\end{equation}
 For conditional moments at $z=e_p^{\rm std}$ (the last standard coordinate vector), the same assertion holds with $C_{k,m}$ replacing $I_{k,m}$ and with the conditional $N,L$. For arbitrary fixed unit $z$ it holds over $\C$ instead of $\Q$. In particular, the scalar image also complexifies to the same formula over $\C$.
 
 For a conditional test with rational coefficients independent of $z$, or with coefficients polynomial in $z,\bar z$ over $\Q$, the numerator has a representative polynomial in $k,z,\bar z$ over $\Q$ of $k$-degree at most $N$. Representatives on the sphere need not be unique. This assertion is not made for arbitrary nonpolynomial coefficient dependence on $z$.
\end{theorem}
The theorem identifies a finite-dimensional function space, not just an upper bound on its possible poles. It is a fixed-column-multidegree statement, unlike an unrestricted polynomial test space. The probability interpretation is restricted to $k>-1$; outside that interval we use only the rational function determined there.

\section{Inclusion by conditional Gram--Schmidt integration}
Fix $z$. Apply Gram--Schmidt in order $z,e_1,\ldots,e_{p-1}$. Before column $j$, let $v_0=z,v_1=u_1,\ldots,v_{j-1}=u_{j-1}$ be the existing orthonormal frame. Decompose
\begin{equation}\label{eq:gs}
 e_j=\sqrt{S_j}\,u_j+\sum_{i=0}^{j-1}\sqrt{X_{ji}}\,e^{\mathrm i\theta_{ji}}v_i.
\end{equation}
Under product spherical measure, the squared moduli have the Dirichlet law with parameters $(p-j,1,\ldots,1)$. This follows by normalizing independent complex Gaussians in the orthogonal components. The phases of the old-span components are uniform and independent, and the new direction $u_j$ is uniform in the complementary sphere. These modulus and old-span phase laws do not depend on the previous frame, and the law of each new direction depends only on that frame. Iterating gives independence of the modulus/phase variables from the completed frame and between different steps. With $U=[u_1,\ldots,u_{p-1},z]$,
\[
 D=\det(U)\prod_{j=1}^{p-1}\sqrt{S_j}.
\]
Tilting by $|D|^{2k}$ therefore shifts the first Dirichlet parameter at every step by $k$. For $k>-1$ the product of the normalizing moments is
\[
 \prod_{a=1}^{p-1}\frac{\Gamma(p)\Gamma(a+k)}{\Gamma(a)\Gamma(p+k)}
 =\prod_{s=1}^{p-1}\left(\frac{s}{s+k}\right)^s.
\]
The last complementary dimension is one, so the unnormalized integral diverges for $k\le-1$. This computation is independent of $z$, which proves \eqref{eq:measure} in both settings.

Expand a charge-matched monomial column by column using \eqref{eq:gs}. Averaging old-span phases forces equal holomorphic and antiholomorphic occurrences for each $v_i$. Let $l_i$ be these paired counts in column $j$, and set $h=d_j-\sum_i l_i\ge0$. The exponent of $S_j$ is $h+r$. The tilted Dirichlet expectation is
\begin{equation}\label{eq:dirichlet}
 \E\left[S_j^{h+r}\prod_{i=0}^{j-1}X_{ji}^{l_i}\right]
 =\frac{\Gamma(p+k)\Gamma(p-j+K)}{\Gamma(p-j+k)\Gamma(p+K)}
 \frac{(p-j+K)_h\prod_i l_i!}{(p+K)_{d_j}}.
\end{equation}
The product of gamma ratios over $j$ equals $R_m(k)$. The frame factor, including $(\det U)^{-m}$, is independent of $k$. Thus $LC_{k,m}/R_m$ is a polynomial in $k$ of degree at most $N$. The scalar version follows by integrating the fixed column as well; any column can be fixed after permutation, so the largest residual degree may be omitted. Row phases also force scalar row charges to equal $m$ and, at $z=e_p^{\rm std}$, conditional integrated-row charges to be $(m,\ldots,m,0)$. These selection rules are necessary, not sufficient for a nonzero moment.

For rational coefficients, evaluate at the $N+1$ nodes $k=r+t$, $t=0,\ldots,N$. There the unnormalized integrand is the ordinary polynomial
\[
 M D^{t+\max(-m,0)}\bar D^{t+\max(m,0)}.
\]
The sphere moments of a monomial $e^\alpha\bar e^\beta$ vanish unless $\alpha=\beta$, and otherwise equal $\prod_i\alpha_i!/(p)_{|\alpha|}$. Hence each node has a rational value in the scalar case and at the standard fixed column, or a rational polynomial representative in $z,\bar z$ in the conditional case. The factors $Z_p,R_m,L$ at these nodes are rational and nonzero. Interpolating $LC/R_m$ or $LI/R_m$ gives the asserted rational-coefficient inclusion and representative. This argument does not require explicit Haar frame coefficients.

\section{Witnesses and equality of the spaces}
We give witnesses whose reduced denominators reach the bound, then construct a basis using lower degrees padded by squared norms.
\begin{lemma}[Longitudinal witness]\label{lem:long}
 At any fixed unit $z$ the conditional test $D_m\prod_{j<p}|z^*e_j|^{2d_j}$ has moment
 \begin{equation}\label{eq:long} C/R_m=\frac{\prod_{j<p}d_j!}{L(x)}.\end{equation}
\end{lemma}
\begin{proof}
 Rotation reduces to $z=e_p^{\rm std}$ (the determinant phase cancels). After absorbing $D_m\chi_m$ into the determinant weight, use the tilt parameter $K$ and lift the integrated columns to Gaussian columns $X_j=\rho_j e_j$ with density proportional to $\exp(-\tr X^*X)|\det[X,z]|^{2K}$. By radial separation the squared radii are independent $\Ga(p+K,1)$ and independent of the angles. The top $(p-1)\times(p-1)$ block carries the entire determinant weight; the last row consists of independent standard complex Gaussians. Thus the numerator Gaussian moment of the row powers is $\prod_{j<p}d_j!$, whereas the radial product is $L(x)$. Removing it and multiplying by the tilt ratio proves the formula.
\end{proof}
\begin{lemma}[Same-row witness]\label{lem:row}
 Let $T=\sum_{j=1}^p d_j$ and $b=d_p=\max_j d_j$. For the scalar test $D_m\prod_{j=1}^p |E_{1j}|^{2d_j}$,
 \begin{equation}\label{eq:row}
 \frac{I}{R_m}=\frac{\prod_{j=1}^p d_j!}{(p)_T}
 \frac{(x+b)_N}{L(x)}.
 \end{equation}
\end{lemma}
\begin{proof}
 Again absorb the phase and shift to $K$. Lift all columns to a square complex Gaussian matrix with density proportional to $\exp(-\tr X^*X)|\det X|^{2K}$. Each column's squared radius has the $\Ga(x,1)$ law by radial separation, independently of the angles and the other radii. Transposition preserves the matrix law, so its first row has the same marginal law as a column; the row's direction is uniform by right-unitary invariance and is independent of its squared radius. Its row moment is $(x)_T\prod_jd_j!/(p)_T$. Divide by the column radial moments $\prod_j(x)_{d_j}$ and use $(x)_T/(x)_b=(x+b)_N$.
\end{proof}
All witnesses have the required bidegrees. In \eqref{eq:row} the roots of the numerator are $-b,-b-1,\ldots,-b-N+1$, while every denominator root is $-a$ with $0\le a<b$; the case $N=0$ is constant. Thus no cancellation occurs, and \eqref{eq:long} has constant nonzero numerator. To prove equality, form a chain of low degrees by adding one at a time to the first $p-1$ columns, beginning at zero and ending at their prescribed degrees. In the scalar case hold the last degree $b$ fixed. Pad each witness along the chain by $\|e_j\|^{2(d_j-d_j')}$ to restore every prescribed degree. Padding is one on the sphere. Let $L_h$ be the product of the first $h$ linear factors along the chain, $0\le h\le N$. Consecutive denominators differ by one factor. The witness at step $h\ge1$ has a strictly higher pole order at the root of this factor than any earlier witness, so the $N+1$ witnesses are independent after division by $R_m$. At $h=0$ the witness is nonzero constant. The inclusion already proved has dimension $N+1$, giving equality over $\Q$ in the scalar and standard conditional cases. At arbitrary fixed $z$, the same proof with complex coefficients gives equality over $\C$. This proves Theorem~\ref{thm:main}.

\section{Sharp reconstruction and explicit bases}
\begin{corollary}[Minimal denominator and dimension]\label{cor:sharp}
 After removing $R_m$, $L$ is the monic least common denominator of the whole prescribed moment space. If $R_m=A_m/B_m$ in reduced form with $B_m$ monic, the monic least common denominator before removing $R_m$ is $B_mL$. The image has dimension $N+1$.
\end{corollary}
\begin{proof}
 The main theorem contains the function $R_m/L$ itself, and gives the degree bound for all other functions. In the variable $x$, all zeros and poles of the reduced $R_m$ have positive locations, from $p+r-s$ and $p-s$ for $1\le s<p$. They are disjoint from the nonpositive roots of $L$. Hence the constant-numerator member attains $B_mL$. The dimension follows from multiplication by the nonzero rational factor.
\end{proof}
For a concrete basis, list $a_1,\ldots,a_N$ by concatenating $(0,\ldots,d_j-1)$ for the integrated columns. In the scalar case the padded witnesses produce, up to nonzero rational constants, the following numerator basis:
\[
 B_h(x)=(x+b)_h\prod_{i=h+1}^{N}(x+a_i),\qquad 0\le h\le N.
\]
Indeed, at $x_j=-b-j$, $B_h(x_j)=0$ for $h>j$, and $B_j(x_j)=(-1)^j j!\prod_{i>j}(a_i-b-j)\ne0$. In the conditional case the numerator basis is simply $\prod_{i=h+1}^N(x+a_i)$, of distinct successive degrees. Negative $x_j$ here are evaluations of polynomials, not of a probability density.

\begin{corollary}[Evaluation-only reconstruction]\label{cor:nodes}
 The $N+1$ distinct nodes $k=r+t$, $0\le t\le N$, suffice for exact recovery by polynomial interpolation. More generally distinct nodes where $R_m/L$ is finite and nonzero suffice. For an arbitrary unknown member of the complexified function space, a deterministic evaluation-only algorithm cannot reconstruct every member from fewer than $N+1$ regular point values, even with adaptive nodes. The analogous rational-space lower bound holds when the query nodes are rational and regular.
\end{corollary}
\begin{proof}
 The upper bound follows by multiplication by $L/R_m$. For the lower bound follow an algorithm's query path on the zero function; a nonzero polynomial of degree at most $N$ can be chosen to vanish at all of its fewer than $N+1$ nodes. The corresponding nonzero moment function gives the same zero-response path. The polynomial may be chosen rational when all nodes are rational. This is not an operation-count lower bound or a lower bound for algorithms receiving the test monomial; a transcendental exact evaluation on a rational polynomial space is outside the rational-node lower-bound model.
\end{proof}

For example, $p=3$, $m=0$, $d=(1,1,24)$ gives $L=x^2$, $N=2$, and three nodes suffice. In the symmetric case $d=(1,1,1)$ the same-row witness is $(x+1)(x+2)/(60x^2)$, while the conditional longitudinal witness with integrated degrees $(1,1)$ is $1/x^2$. No asymmetric degree assumption is necessary.

\section{Gaussian formulation and relation to existing integration theory}
Let $c=p$ (scalar) or $c=p-1$ (standard fixed column). On $p\times c$ matrices let $\E_G$ be standard complex Gaussian probability, and write $D_X=\det X$ or $\det[X,e_p^{\rm std}]$, respectively. Put
\[
 J_{k,m}(M)=\E_G[M(X)|D_X|^{2k}\chi_m(D_X)],\qquad
 G_c(K)=\prod_{s=1}^{c}\frac{\Gamma(s+K)}{\Gamma(s)}.
\]
Radial separation gives $J=Z_p(k)I\prod_{j\le c}\Gamma(x+d_j)/\Gamma(p)$ (replace $I$ by $C$ in the conditional case). The normalizer is $G_c(K)=Z_p(K)[\Gamma(x)/\Gamma(p)]^c$, either by the same separation or the square Gaussian determinant moment. Therefore
\begin{equation}\label{eq:gaussian}
 \left\{\frac{J}{G_c(K)}\right\}=
 \begin{cases}(x)_b\Q[k]_{\le N},&c=p,\\
 \Q[k]_{\le N},&c=p-1.
 \end{cases}
\end{equation}
This equality uses exactly the fixed degrees in Theorem~\ref{thm:main}, and extends over $\C$. It is a statement about a normalized quotient on $k>-1$ and its polynomial continuation, not a continuation of a physical source.

The determinant-weighted correlation distributions and their hyperspherical coordinates are established in Forrester--Zhang \cite{FZ}; Haar polynomial integration and phase-twisted special-unitary integration are established in \cite{CS,BVC}. More precisely, put $G=E^*E$. At $k=0$ the induced law of $G$ is uniform on complex correlation matrices (their Remark 9(2) with $\beta=2$ and square Gaussian input). At general $k$ its density is proportional to $(\det G)^k$. Since $\det G=|D|^2$, their normalization constant $C^{(c)}_{k,p}$ in Proposition 8, equation (4.27) of arXiv:1812.07685v1, satisfies
\[
 Z_p(k)=\frac{C^{(c)}_{k,p}}{C^{(c)}_{0,p}}=\prod_{s=1}^{p-1}\left(\frac{s}{k+s}\right)^s.
\]
Their Proposition 10 also directly yields $R_m(k)$ by the determinant moment of order $r$. Neither formula is asserted as new here. The Gaussian lifts above are instances of induced Gaussian laws \cite{Fischmann}. A second, more computational derivation of the inclusion, recorded in Appendix~\ref{app:polar}, uses the complex Wishart moment calculus \cite{GLM}.

Equation~\eqref{eq:gaussian} relates the fixed-degree problem to the determinant-character specialization of the Godement--Jacquet matrix zeta integral: with Haar measure proportional to $|D_X|^{-2p}\dd X$, complex norm $|D_X|_{\C}=|D_X|^2$, and zeta exponent $s+(p-1)/2$, its scalar parameter is $s=k+(p+1)/2$ (for a consistently chosen Gaussian). Compare the test-vector theory in \cite{Humphries,Lin}. An unrestricted polynomial-Gaussian gamma-factor span is also stated in the online notes \cite{Notes}. For the complex-field test-vector problem see also Ishii \cite{Ishii}; Lin treats the real case. The exact fixed-column-multidegree image, rather than the existence of gamma factors or polynomial moments, is the claim examined here. Moreover, the entry-moment and Jucys--Murphy formulas already appear together in Cunden--Dahlqvist--O'Connell \cite{CDO}, preprint Propositions 3--4. Appendix~\ref{app:coset} explicitly deduces the scalar inclusion and a positive-coefficient Gram-monomial quotient from these classical identities. The entry-moment identity is already explicit in Graczyk--Letac--Massam \cite[Corollary 6, equation (4.1), p.~297]{GLM}, as a consequence of their Theorem 1. With identity scale it reduces to the cycle-weighted sum used in Appendix~\ref{app:coset}. Combining the classical correlation law with this formula and independent column radii also evaluates each balanced Gram product directly. Thus scalar inclusion is a direct consequence of established integration and permutation formulas, not a priority claim. The fixed-multidegree equality, its conditional counterpart and sharpness are the specific synthesis proved here; an equivalent earlier result has not been ruled out. In particular the present note does not assert that the fixed-degree result is inaccessible by other classical techniques.

\section{Charged harmonic sectors and forced zeros}\label{sec:sectors}
We now pass from individual polynomial moments to squared norms of orthogonal projections. Write $\sigma=\sigma_p^{\otimes p}$, use the inner product linear in its first argument, and put
\[
 f_{k,m}=Z_p(k)^{-1}|D|^{2k}(D/|D|)^m,\qquad
 M=|m|,\quad s=k-M/2,\quad d=p+M.
\]
Thus $I_{k,m}(h)=\langle h,f_{k,m}\rangle_\sigma$ whenever the latter pairing is defined. The symbol belongs to $L^2(\sigma)$ exactly when $k>-1/2$, by \eqref{eq:measure}. For $k>-1$ it pairs integrably with every bounded polynomial. For each column let $V_{l,m}$ denote the restrictions of polynomials of bidegree $(l+\max(m,0),l+\max(-m,0))$ to the sphere; set $V_{-1,m}=0$. Padding with the squared norm gives nested spaces, and $H_{l,m}=V_{l,m}\ominus V_{l-1,m}$ is their orthogonal difference. For a label vector $\ell=(l_1,\ldots,l_p)$ let $E^{(p)}_{\ell,m}(k)$ denote the squared norm of the finite-dimensional Riesz representative on $\bigotimes_i H_{l_i,m}$. This is the squared $L^2$ projection norm when $k>-1/2$. The use of $E$ with subscripts here denotes an energy, not the matrix of columns.

\begin{theorem}[Forced zeros and harmonic reconstruction]\label{thm:forced}
Let $b=\max_i l_i$, $N=\sum_i l_i-b$, and $L(x)$ be as in \eqref{eq:LN} with residual degrees $l_i$ sorted. Put $F_b(s)=\prod_{j=0}^{b-1}(s-j)$, with $F_0=1$. For every $k>-1$,
\begin{equation}\label{eq:sectorSOS}
 E^{(p)}_{\ell,m}(k)=\frac{R_m(k)^2 F_b(s)^2}{L(p+K)^2}P_{\ell,m}(k),
 \quad P_{\ell,m}\in\Q[k],\quad \deg P_{\ell,m}\le 2(N-b).
\end{equation}
Here $P_{\ell,m}$ is nonnegative on the entire real line. If $b>N$ the sector vanishes identically; if $b=N$ the residual polynomial is a nonnegative constant. When $b\le N$, $2(N-b)+1$ distinct regular scalar energy evaluations away from the forced zeros suffice for reconstruction. Alternatively $N-b+1$ vector moment evaluations suffice. These are sufficient counts, not optimality assertions about the nonlinear energy class.
\end{theorem}
\begin{proof}
Use the monomial basis in coordinates and conjugates, with rational coefficients. All unweighted Gram entries are rational and real, by the sphere monomial formula of Section~2. Removing null directions and solving the rational linear constraints for orthogonality to the preceding degree gives a rational basis for each $H_{l_i,m}$. Tensoring gives a basis with positive definite rational Gram matrix $G$. Norm padding represents each basis element by the fixed bidegrees of Theorem~\ref{thm:main}; hence its mean is $R_m(k)Q_j(k)/L(p+K)$ with $\deg Q_j\le N$. At $k=M/2+n$, $n=0,\ldots,b-1$, the symbol equals $D_m |D|^{2n}/Z_p(k)$, a polynomial of residual degree $n$ in every leg. A leg with label $b$ is orthogonal to $V_{n,m}$, so each $Q_j$ vanishes at these $b$ distinct points (the normalization is nonzero there). If $b>N$, all $Q_j$ vanish. Otherwise write $Q_j=F_b(s)A_j(k)$ with rational polynomials of degree at most $N-b$. The squared norm equals $R_m^2 F_b^2 A^{\mathsf T}G^{-1}A/L^2$. The latter numerator is nonnegative for all real arguments by positive definiteness, and has the stated degree. Polynomial interpolation yields the counts. Conjugation interchanges positive and negative charges, leaving the squared energies unchanged.
\end{proof}

\section{Covariant projection and effective dimension}\label{sec:dimshift}
Let $B_\ell^{(p)}$ consist of balanced Gram polynomials of residual degree at most $l_i$ in leg $i$, restricted to unit columns. The box spaces are nested componentwise. The norm-padding convention identifies them with invariant balanced polynomials of the prescribed residual degrees. The following identification is stronger than equality of determinant distributions: it identifies the exact orthogonal differences.
\begin{theorem}[Covariant Gram spaces and dimension raising]\label{thm:dimraise}
In the box $\bigotimes_i V_{l_i,m}$, the row-covariant subspace of character $\det(U)^m$ under simultaneous $U\in U(p)$ is exactly $D_m B_\ell^{(p)}$. Multiplication by $D_m$ transports the $\mu_M$ inner product to the unweighted inner product with squared-norm multiplier $Z_p(M)$, and transports the functional to $R_m(k)\mu_K$. In particular the $\mu_M$ box projectors commute and their products equal the projector on the componentwise minimum box (on their common invariant closure).

For $q\le p$ write $\Delta_q$ for the determinant of the $q$-column Gram matrix in dimension $d$. On $(S^{2d-1})^p$ define the rectangular symbol $g_p=\Delta_p^s/Z_{d,p}(s)$, with $Z_{d,p}(s)=\E[\Delta_p^s]$. This is integrable throughout $k>-1$, since $d-p+1+s=1+k+M/2>0$. Denote its finite balanced-sector energy on the $p$ directions by $\mathcal E^{(d,p)}_{\ell}(s)$. Then
\begin{equation}\label{eq:rectdirect}
 E^{(p)}_{\ell,m}(k)=\frac{R_m(k)^2}{Z_p(M)}\mathcal E^{(d,p)}_{\ell}(s),\qquad k>-1.
\end{equation}
Let $\ell^+$ extend $\ell$ by $M$ trailing zero labels. In the square effective-dimension notation this also gives
\begin{equation}\label{eq:dimraise}
 E^{(p)}_{\ell,m}(k)=\frac{R_m(k)^2}{Z_p(M)}E^{(d)}_{\ell^+,0}(s).
\end{equation}
The square effective-dimension identity is an identity of finite representatives for $s>-1$; for $k>-1$ with $s\le-1$ its right side is interpreted by rational continuation, not as a square-matrix probability law. Equation~\eqref{eq:rectdirect}, by contrast, always uses an actual rectangular probability tilt on the stated finite domain. Its full expansion is square integrable exactly when $k>-1/2$.
\end{theorem}
\begin{proof}
For $m=M\ge0$, a polynomial covariance identity on the spheres extends by multihomogeneity to arbitrary columns. Treat the holomorphic matrix $A$ and the conjugate transpose variables $B$ independently. The identity $P(UA,BU^{-1})=\det(U)^M P(A,B)$ extends from the unitary group to the complex general linear group by the density argument of Appendix~\ref{app:polar}. Setting $U=A^{-1}$ gives $P(A,B)=\det(A)^M P(I,BA)$ for invertible $A$, and hence as a polynomial identity. Column scalings show that the remaining polynomial has balanced residual degrees $l_i$ in the Gram entries; norm padding allows smaller degrees. The converse is immediate, and $m<0$ follows by conjugation. The inner-product and mean identities follow from $|D_m|^2=|D|^{2M}$ and $D_m\chi_m=|D|^M$.

Character averaging is the orthogonal projector onto the row-covariant subspace and commutes with every tensor box projection. Before restriction the product of two box projections equals the minimum-box projection by single-leg nesting. Transferring by the scaled isometry $g\mapsto D_m g/\sqrt{Z_p(M)}$ proves the same rule for the weighted Gram boxes; it is not assumed for arbitrary correlated measures. Exact-sector norms are obtained by taking one backward difference in each label of the box norm. Consequently the normalized energy
\begin{equation}\label{eq:Udef}
 U_\ell=Z_p(M)E^{(p)}_{\ell,m}(k)/R_m(k)^2
\end{equation}
is the squared norm of the $\mu_K$ mean functional on the exact $\mu_M$ Gram sector.

For $q$ directions in dimension $D\ge q$, write the Gram determinant as the product of squared Gram--Schmidt residual lengths. Under its power-$t$ tilt the old-span squared coordinates and residual at step $j$ have Dirichlet parameters $(1,\ldots,1,D-j+1+t)$, with independent uniform old-component phases; these laws determine the Gram matrix recursively. This requires $D-q+1+t>0$ (for $q\ge2$). Marginalizing later directions leaves the earlier law unchanged, since the later residual distributions do not depend on the earlier frame. In particular, the $p$-column reference law with $(p,M)$ equals the unweighted rectangular Gram law with $(d,0)$, and the target law with $(p,K)$ equals the rectangular Gram law with $(d,s)$, since $p+K=d+s$. Both rectangular laws exist directly for every $k>-1$. Row invariants of $p$ directions in dimension $d$ are precisely their Gram polynomials: append $d-p$ unused columns and apply the square invariant factorization at charge zero; the zero bidegrees of the unused columns force their absence. Thus every finite reference Gram matrix and target moment agrees in the rectangular model, and so do the box differences. This proves \eqref{eq:rectdirect} without using analytic continuation. For the square effective-dimension model at $s>-1$, integrating out the unused columns gives the same rectangular law, proving \eqref{eq:dimraise}. The finite energies in that equality are rational, with shifted denominator $(d+s)_{l_i}=(p+K)_{l_i}$ nonzero for $k>-1$, so it also gives the indicated rational continuation. Finally, the smallest residual beta parameter of the rectangular reference law is $d-p+1$, and $d-p+1+2s=1+2k$; this gives the exact square-integrability domain.
\end{proof}

\begin{corollary}[Pair and first triple sectors]\label{cor:pairtriple}
In the normalization \eqref{eq:Udef}, the zero sector has $U_0=1$. Exactly two nonzero labels must be equal, and their common value $l$ gives
\begin{equation}\label{eq:pair}
 U_{(l,l,0,\ldots)}=\frac{2l+d-1}{d-1}\frac{F_l(s)^2}{(d+s)_l^2}.
\end{equation}
For $p\ge3$ the sector with three labels equal to one has
\begin{equation}\label{eq:triple}
 U_{(1,1,1,0,\ldots)}=\frac{2(d+1)^2s^2(d+2s)^2}{(d-2)(d-1)(d+2)(d+s)^4}.
\end{equation}
\end{corollary}
\begin{proof}
Unequal pair labels vanish by Theorem~\ref{thm:forced}. In the effective dimension $d$, $x=|g_{12}|^2$ has reference law $\mathrm{Beta}(1,d-1)$ and target law $\mathrm{Beta}(1,d-1+s)$. The invariant balanced box in two legs consists of powers of $x$ up to the smaller degree. Its exact equal-label sector is the Jacobi polynomial ${}_2F_1(-l,l+d-1;1;x)$, of reference squared norm $(d-1)/(2l+d-1)$ and tilted mean $F_l(s)/(d+s)_l$ by the terminating Chu--Vandermonde identity. This yields \eqref{eq:pair}.

For three labels one, set $x=|g_{12}|^2$, $y=|g_{13}|^2$, $z=|g_{23}|^2$, $t=\operatorname{Re}(g_{12}g_{23}g_{31})$. The invariant even box is spanned by $1,x,y,z,t$ (cycles of length two and three), and the odd cycle has zero mean under conjugation symmetry. The sum of the lower boxes is spanned by $1,x,y,z$. The exact even sector is generated by $h=t-(x+y+z)/d+2/d^2$. Indeed the reference moments are
\[
\begin{gathered}
 \E[x]=1/d,\quad\E[x^2]=2/[d(d+1)],\quad \E[xy]=1/d^2,\\
 \E[t]=1/d^2,\quad \E[tx]=2/[d^2(d+1)],\quad
 \E[t^2]=(d+7)/[2d^2(d+1)^2].
\end{gathered}
\]
They follow by writing the third column in the frame of the first two: $x\sim\mathrm{Beta}(1,d-1)$ independently of $(A,B,1-A-B)\sim\mathrm{Dir}(1,1,d-2)$; $t=xA+\sqrt{x(1-x)AB}\cos\theta$ with independent uniform $\theta$. The displayed moments and permutations show orthogonality and give $\|h\|^2=(d-2)(d-1)(d+2)/[2d^4(d+1)^2]$. The target mean is $1/(d+s)^2-3/[d(d+s)]+2/d^2=s(d+2s)/[d^2(d+s)^2]$. Divide its square by the reference norm. Both formulas extend by the rational identity in Theorem~\ref{thm:dimraise}.
\end{proof}

\section{Support-conditioned marginal energies and tails}\label{sec:tails}
For the remainder of this section assume $k>-1/2$. Unlike finite representatives, the full squared-norm sums require this condition. In effective dimension $d$ let $\Delta_q$ be the Gram determinant of $q$ independent unit directions, $0\le q\le p$, with $\Delta_0=\Delta_1=1$. Define
\begin{equation}\label{eq:Bq}
 Z_{d,q}(t)=\prod_{i=1}^{q-1}\left(\frac{d-i}{d-i+t}\right)^{q-i},\quad
 B_q=\frac{Z_{d,q}(2s)}{Z_{d,q}(s)^2},\quad B_0=B_1=1.
\end{equation}
Empty products are one. A support is the subset of the original $p$ indices with positive residual label.
\begin{theorem}[Total and support energies]\label{thm:support}
For a specified subset of size $q$, the normalized energy summed over all labels supported in that subset equals $B_q$. The energy on exactly that subset is
\begin{equation}\label{eq:Wq}
 W_q=\sum_{i=0}^q(-1)^{q-i}\binom qi B_i\ge0,\qquad
 B_p=\sum_{q=0}^p\binom pq W_q.
\end{equation}
In particular $W_0=1$, $W_1=0$, and the original total energy is
\[
 \sum_{\ell} E^{(p)}_{\ell,m}(k)=Z_p(2k)/Z_p(k)^2,
\]
independent of the charge.
\end{theorem}
\begin{proof}
Product harmonic sectors exhaust the appropriate charge subspace: polynomials are dense on the spheres, phase averaging selects the charge, and the nested degree spaces exhaust these polynomials. Parseval gives the original total. To identify each subset sum use the rectangular probability model $g_q=\Delta_q^s/Z_{d,q}(s)$ on $q$ directions in $\C^d$. Successive residual norms have independent $\mathrm{Beta}(d-j+1,j-1)$ laws, $2\le j\le q$; their moments give \eqref{eq:Bq} for $t>-(d-q+1)$. By \eqref{eq:rectdirect} and marginalization of the later residuals, the rectangular finite sector energies coincide directly with $U_\ell$ on the given subset; unused directions have zero label. Crucially $d-q+1+2s=p-q+1+2k>0$, so the rectangular model is actually square integrable even in cases where the $d$-column square model at $s$ is not. No probability interpretation of a divergent square integral is needed. Completeness gives its norm $B_q$. Partition by exact support and invert the binomial sum to obtain \eqref{eq:Wq}.
\end{proof}

\begin{theorem}[One-leg marginals]\label{thm:marginal}
For $2\le q\le p$ put $A=d-q+1$, $b'=q-1$ and
\begin{equation}\label{eq:aq}
 a_{q,l}=\frac{2l+d-1}{d-1}\frac{(d-1)_l(b')_l}{l!(A)_l}
             \frac{F_l(s)^2}{(d+s)_l^2}.
\end{equation}
The sum of normalized energies with one distinguished leg fixed at $l$ and support contained in a given $q$-subset is $J_{q,l}=B_{q-1}a_{q,l}$. Take $J_{1,l}=\mathbf1_{l=0}$. For $l>0$, the exact-support marginal and its tail, for integer $L\ge0$, are
\begin{align}
 j_{q,l}&=\sum_{i=1}^q(-1)^{q-i}\binom{q-1}{i-1}J_{i,l},\\
 H_q(L)&=B_q-B_{q-1}\sum_{l=0}^L a_{q,l},\\
 h_q(L)&=\sum_{i=1}^q(-1)^{q-i}\binom{q-1}{i-1}H_i(L)
       =W_q-\sum_{l=1}^L j_{q,l},\label{eq:hq}
\end{align}
where $H_1(L)=0$. All these masses are nonnegative; at rational $k$ the finite formulas are rational.
\end{theorem}
\begin{proof}
In the rectangular model fix the other $q-1$ directions. The distinguished residual squared length $x$ in their orthogonal complement has reference law $\mathrm{Beta}(A,b')$, independent in distribution of the other frame, and $\Delta_q=\Delta_{q-1}x$. The subgroup $U(A)\times U(b')$ leaves the splitting invariant. Averaging balanced polynomial tests gives precisely polynomials of degree at most $l$ in $x$; hence the exact single-leg invariant line is the Jacobi polynomial $Q_l(x)={}_2F_1(-l,l+d-1;A;x)$. Its reference norm and its target mean under $\mathrm{Beta}(A+s,b')$ are
\[
 n_l=\frac{d-1}{2l+d-1}\frac{l!(b')_l}{(A)_l(d-1)_l},\qquad
 e_l=\frac{(-1)^l F_l(s)(b')_l}{(A)_l(d+s)_l}.
\]
The norm follows from Jacobi orthogonality \cite{DLMF}. For the mean, apply Rodrigues' formula
\[
 Q_l=\frac{x^{1-A}(1-x)^{1-b'}}{(A)_l}
       \frac{\dd^l}{\dd x^l}[x^{A+l-1}(1-x)^{b'+l-1}].
\]
Integrate against $x^s$ times the reference beta density, integrate by parts $l$ times and divide by the tilted normalization. The boundary terms vanish, since at zero their order is $A+s>0$ and at one it is at least $b'>0$. The single-leg projection energy is $e_l^2/n_l=a_{q,l}$. The other factor $g_{q-1}$ contributes norm $B_{q-1}$; completeness in all remaining legs gives $J_{q,l}$. For positive $l$ (and for $l>L$), invert the subset sum over the other $q-1$ indices. This proves the remaining formulas, with nonnegativity following from their projection interpretations rather than from numerical subtraction.
\end{proof}

\begin{remark}[Classical summation check]
The one-leg series itself is a special case of the Rogers--Dougall very-well-poised ${}_5F_4(1)$ sum \cite[Eq.~16.4.9]{DLMF}. Set $a=d-1$, $b=q-1$, $c=-s$ and take the fourth independent parameter also equal to $-s$. The term of index $l$ is exactly $a_{q,l}$ in \eqref{eq:aq}, since $(a/2+1)_l/(a/2)_l=(2l+a)/a$. The convergence condition is $A+2s>0$. Substitution in the classical gamma quotient gives
\[
 \sum_{l\ge0}a_{q,l}=\frac{\Gamma(A)\Gamma(d+s)^2\Gamma(A+2s)}{\Gamma(d)\Gamma(A+s)^2\Gamma(d+2s)}
 =\frac{B_q}{B_{q-1}},
\]
where the second equality uses the product of beta residual moments. This independently checks the normalization, and precludes a novelty claim for the scalar series evaluation. With two real exponents $s,t$ in the beta mean formula, the mixed summand has $F_l(s)F_l(t)/[(d+s)_l(d+t)_l]$ instead of its square counterpart. The same classical sum yields $\E[x^{s+t}]/(\E[x^s]\E[x^t])$ for $A+s,A+t,A+s+t>0$; if either exponent is a nonnegative integer the sum terminates. This last terminating identity also follows by expanding that polynomial in the finite Jacobi basis, without requiring the other symbol to be in $L^2$. The contribution examined here concerns the use of these scalar coefficients in exact-support sectors and coupled tail certification, not the hypergeometric summation itself.
\end{remark}

\begin{theorem}[Certified joint tails and sharp order]\label{thm:tail}
For a fixed exact support of size $q\ge2$ let $T_q(L)$ be its normalized energy with maximum label greater than $L$. Then
\begin{equation}\label{eq:tailbound}
 h_q(L)\le T_q(L)\le\min(W_q,q h_q(L)).
\end{equation}
Known finite inside and outside masses $A_{\rm in},A_{\rm out}$ further bound $T_q$ above by $W_q-A_{\rm in}$ and below by $A_{\rm out}$. For $q=2$, $T_2=h_2$. For any nonnegative nonincreasing weight $w$ on positive integers and $J\ge L+1$,
\begin{equation}\label{eq:weightedtail}
 \sum_{\max \ell>L} w(\max \ell)U_\ell
 \le w(L+1)T_q(L)-\sum_{j=L+1}^{J}(w(j)-w(j+1))h_q(j),
\end{equation}
where the sum on the left is on the specified support. Certified upper and lower bounds may replace $T_q$ and $h_q$, respectively. If $s$ is a nonnegative integer, the tail vanishes for $L\ge s$. Otherwise, for fixed parameters,
\begin{equation}\label{eq:rate}
 T_q(L)=\Theta\bigl(L^{-2(p-q+1+2k)}\bigr).
\end{equation}
For a weight comparable above and below to $n^{-\gamma}$ at large $n$, $\gamma\ge0$, the weighted tail has the same order with an additional factor $L^{-\gamma}$. In particular the full-support decay exponent is $2+4k$, independent of $m$ except for polynomial termination.
\end{theorem}
\begin{proof}
The event that a given label exceeds $L$ is contained in the event that the maximum exceeds $L$, which is the union of $q$ such events. Exchangeability and nonnegative energies give \eqref{eq:tailbound}; the exact pair rule gives equality for $q=2$. Known masses give the additional bounds. For $n>L$, express $w(n)$ as $w(L+1)$ minus the sum of successive nonnegative weight differences through $n-1$. Sum this identity over sectors (Tonelli on the differences), keep differences only through $J$, and apply the lower bound on $T_q(j)$. This proves \eqref{eq:weightedtail} without assuming independence of the labels.

For nonnegative integer $s$, $f_{k,m}$ is a polynomial of residual degree $s$ on each leg. Otherwise $F_l(s)^2=(-s)_l^2$ and gamma-ratio asymptotics \cite[\S5.11(iii)]{DLMF} give
\[
 a_{q,l}\sim C_q l^{-1-2(A+2s)},\qquad
 C_q=\frac{2\Gamma(A)\Gamma(d+s)^2}{(d-1)\Gamma(d-1)\Gamma(b')\Gamma(-s)^2}>0.
\]
Here $A+2s>0$. Summation of the power gives $H_q(L)\sim B_{q-1}C_q L^{-2(A+2s)}/[2(A+2s)]$. For every smaller support of size $i\ge2$ the exponent is strictly larger, so \eqref{eq:hq} gives $h_q(L)\sim H_q(L)$. The bounds \eqref{eq:tailbound} prove \eqref{eq:rate}. For weighted tails the upper bound follows directly. For the lower bound choose a fixed $C>1$ large enough that $q h_q(\lfloor CL\rfloor)\le h_q(L)/2$ eventually. The shell between $L$ and $\lfloor CL\rfloor$ then has mass at least $h_q(L)/2$, and the weight there is bounded below by a positive constant times $L^{-\gamma}$. The constants depend on the fixed parameters; neither a joint-tail leading constant nor uniform asymptotics in $m,k$ are asserted.
\end{proof}

\section{Dirichlet radial energies and joint degree budgets}\label{sec:radial}
In this section the radial simplex has coordinates $x_i\ge0$, $\sum_i x_i=1$; $x$ no longer denotes the scalar parameter $p+K$ of Section~1. Let $\mu=\mathrm{Dir}(\alpha)$ and $\nu=\mathrm{Dir}(\beta)$ on that simplex with positive shape vectors, and assume $2\beta_i-\alpha_i>0$ for every $i$. With $\mathcal B(\alpha)=\prod_i\Gamma(\alpha_i)/\Gamma(\sum_i\alpha_i)$, the density ratio $\rho=\dd\nu/\dd\mu$ satisfies
\begin{equation}\label{eq:Lrad}
 L_{\rm rad}:=\|\rho\|_\mu^2=\mathcal B(\alpha)\mathcal B(2\beta-\alpha)/\mathcal B(\beta)^2.
\end{equation}
For a nonnegative real vector $a$, let $V(a,H)=x^a\mathcal P_{\le H}$, with $x^a=\prod_i x_i^{a_i}$ and $\mathcal P_{\le H}$ polynomials restricted to the simplex of total degree at most $H$. Use the zero space for $H<0$. Write $Q^{\alpha,\beta}_p(a,n)$ for the difference of the squared projection norms of $\rho$ onto $V(a,n)$ and $V(a,n-1)$. It is nonnegative, and is zero for $n<0$. Their sum equals $L_{\rm rad}$: multiplication by $x^a$ identifies the problem with a polynomial Gram space of weight $\mathrm{Dir}(\alpha+2a)$ times a positive normalization, and polynomials are dense there (divide by $x^a$ in the interior, a.e.).

\begin{theorem}[Radial degree recursion and charge shift]\label{thm:radial}
For $p=1$, $Q_1(a,0)=1$ and the other degrees are zero. For $p\ge2$ split $u=x_p$, $y_i=x_i/(1-u)$ for $i<p$, put $A=\sum_{i<p}\alpha_i$, $B=\sum_{i<p}\beta_i$, $a'=a_{<p}$ and $v=\sum_{i<p}a_i$. For $h=v+j$, let $J_t$ be the degree-$t$ Jacobi polynomial for $\mathrm{Beta}(\alpha_p+2a_p,A+2h)$ normalized at zero, and define
\begin{equation}\label{eq:Krad}
\begin{split}
 K_t(h)={}&\frac{(\E_{\mathrm{Beta}(\beta_p,B)}u^{a_p}(1-u)^h)^2}
 {\E_{\mathrm{Beta}(\alpha_p,A)}u^{2a_p}(1-u)^{2h}}\\
 &\qquad\times\frac{(\E_{\mathrm{Beta}(\beta_p+a_p,B+h)}J_t)^2}
 {\E_{\mathrm{Beta}(\alpha_p+2a_p,A+2h)}J_t^2}.
\end{split}
\end{equation}
Then, with the lower-dimensional shapes restricted to the first $p-1$ indices,
\begin{equation}\label{eq:radrec}
 Q_p(a,n)=\sum_{j=0}^n Q_{p-1}(a',j)K_{n-j}(v+j).
\end{equation}
For $a=\ell+r\mathbf1$ with $r=M/2$ as above,
\begin{equation}\label{eq:radcharge}
 Q_p^{\alpha,\beta}(\ell+r\mathbf1,n)=C_r Q_p^{\alpha+2r\mathbf1,\beta+r\mathbf1}(\ell,n),
 \quad C_r=\frac{(\E_\nu\prod_i x_i^r)^2}{\E_\mu\prod_i x_i^{2r}}.
\end{equation}
The finite recursion has rational coefficients and energies for rational shapes and integer $a$. Nonintegral $a$ may introduce gamma ratios; in particular $C_r$ need not be rational for odd $M$.
\end{theorem}
\begin{proof}
In the split coordinates, $u$ and $y$ are independent under both Dirichlet laws, with the indicated beta law and the restricted Dirichlet law. Take a degree-compatible orthogonal basis on the lower simplex of functions $y^{a'}p_j(y)$, where $p_j$ is of degree $j$ in the orthogonal difference of the corresponding weighted polynomial space. Multiply by $u^{a_p}(1-u)^{v+j}J_t(u)$. After division by $x^a$, the remaining factor is a polynomial of degree at most $j+t$, because $(1-u)^jp_j(y)$ homogenizes $p_j$. Different lower basis elements are orthogonal by $y$ integration; for the same lower element different $t$ are orthogonal by the beta weight. For $p\ge3$ the multiplicity of lower degree $j$ is $\binom{j+p-3}{p-3}$, and summing over $j+t\le H$ gives $\binom{H+p-1}{p-1}$, the dimension on the simplex. For $p=2$ the lower space is the single point $p=1$. Thus these form a degree-compatible basis. Factoring the squared mean divided by the squared norm gives \eqref{eq:Krad} and summing yields \eqref{eq:radrec}. This uses the classical simplex Jacobi construction \cite{DX,GS}. For \eqref{eq:radcharge}, multiplication by $\prod_i x_i^r$ changes the Gram weight to $\alpha+2r\mathbf1$ with factor $\E_\mu\prod_i x_i^{2r}$, and changes the mean weight to $\beta+r\mathbf1$ with factor $\E_\nu\prod_i x_i^r$. Apply this to cumulative projection norms, then subtract consecutive degrees.
\end{proof}

For an independent product of column directions and column-length fractions, assume $k>-1/2$ and consider the product symbol $f_{k,m}\rho$. In a homogeneous global bidegree slice with nonnegative integer smaller degree $H$ and charge difference $pm$, the only contributing per-column phase charges are $(m,\ldots,m)$, since all other characters are orthogonal to the symbol under independent phase rotations. A directional harmonic label $l_i$ of charge $m$ contributes a factor $x_i^{l_i+r}$ on substituting a column of length $\sqrt{x_i}$. The remaining radial factor is a polynomial of degree at most $H-|\ell|$, where $|\ell|=\sum_i l_i$ and $H$ is the smaller global bidegree (the larger is $H+pM$). To justify the slice description, decompose each homogeneous column polynomial into harmonic differences and squared-norm traces, then use $\sum_i x_i=1$ to pad the global degree; conversely each such product comes from these homogeneous polynomial traces. Different directional sectors are orthogonal by the product measure, and within a fixed sector the radial basis above is degree-compatible. Hence the joint energy at angular label $\ell$ and residual radial degree $n$ is exactly
\begin{equation}\label{eq:jointenergy}
 E^{(p)}_{\ell,m}(k) Q_p(\ell+r\mathbf1,n),\qquad |\ell|+n=H.
\end{equation}
This assertion requires the stated independent reference measure and product symbol. It is not an independence assertion for the distribution of angular and radial \emph{degree indices}.

\begin{theorem}[Nested radial envelopes]\label{thm:envelopes}
At fixed charge and budget $H$, define
\[
 R_\ell(H)=L_{\rm rad}-\sum_{n=0}^{H-|\ell|}Q_p(\ell+r\mathbf1,n)
\]
(an empty sum is zero). If $\ell\le\ell'$ componentwise, $R_\ell(H)\le R_{\ell'}(H)$; each is nonincreasing in $H$. On a box $\ell^-\le\ell\le\ell^+$, the radial mass in a degree window $A_0\le H\le B_0$ is at most
\begin{equation}\label{eq:window}
 \min\{R_{\ell^+}(A_0-1),R_{\ell^+}(A_0-1)-R_{\ell^-}(B_0)\}.
\end{equation}
For a specified exact support of size $q\ge2$ and integer maximum label $n>0$, let $\ell^+$ equal $n$ on the support and zero elsewhere. Its joint mass above budget $H$ is at most
\begin{equation}\label{eq:shellbound}
 \frac{R_m(k)^2}{Z_p(M)}\,qj_{q,n}\,R_{\ell^+}(H).
\end{equation}
For $q=2$ replace $qj_{q,n}$ by $j_{2,n}$. Any tighter certified directional shell bound may be substituted. For the window use \eqref{eq:window} in place of the radial tail. Here the angular bounds require $k>-1/2$.
\end{theorem}
\begin{proof}
At the fixed budget, the space $x^{\ell'+r\mathbf1}\mathcal P_{\le H-|\ell'|}$ is a subspace of $x^{\ell+r\mathbf1}\mathcal P_{\le H-|\ell|}$: multiply the polynomial by $x^{\ell'-\ell}$, of degree $|\ell'|-|\ell|$. This includes the zero-space case. Residual norms decrease under inclusion; increasing $H$ also enlarges the space. A window mass equals $R_\ell(A_0-1)-R_\ell(B_0)$, bounded by monotonicity and nonnegativity. The angular shell is the union of the $q$ events that a specified leg equals $n$ while all are at most $n$. Dropping the latter condition bounds its normalized mass by $qj_{q,n}$. For a pair there is only the equal-label shell. Multiply by the common charged normalization and the uniform radial envelope using \eqref{eq:jointenergy}, and sum. There is no multiplication of arbitrary marginal probabilities.
\end{proof}

\begin{proposition}[Positive-excess weighted transfer]\label{prop:excess}
Suppose a total remaining mass bound $R$ and retained charge caps $C_c$ are available, where the charges are disjoint. Let $\lambda\ge0$ bound the weights on omitted charges; each retained nonzero charge $c$ has a weight cap $w_c\ge\lambda$. For charge zero assume the pure radial sector has weight zero and the other weights are bounded by a nonnegative nonincreasing function $w(n)$ of maximum label. Let $U_n$ bound the remaining charge-zero mass at maximum label $n$, for $1\le n\le J$. If $b_0=w(J+1)\ge\lambda$, the weighted remaining mass is at most
\begin{equation}\label{eq:excess}
 \lambda R+\sum_{c\ne0\ {
m retained}}(w_c-\lambda)C_c
 +(b_0-\lambda)C_0+\sum_{n=1}^J(w(n)-b_0)U_n.
\end{equation}
\end{proposition}
\begin{proof}
Chargewise majorize by a common baseline $\lambda$ plus the nonnegative excesses. In charge zero, $b_0$ bounds all weights for $n>J$ and also the pure radial weight; add the positive differences for the finite shells. Each term bounds its actual contribution by an upper cap multiplied by a nonnegative coefficient. The caps need not sum to $R$. Minimizing over certified choices of $J$ or taking the minimum with an inherited upper bound is safe; no optimal allocation is asserted.
\end{proof}

\section{Exact examples and a conditional receiver application}\label{sec:example}
\paragraph{Directional bank.} For $p=3,m=0$, use the Gram variables $x,y,z,t$ of Corollary~\ref{cor:pairtriple}, now with the complex cycle $t=g_{12}g_{23}g_{31}$. The conjugation-even invariant box is spanned by $x^a y^b z^c\operatorname{Re}(t^h)$ with $a+b+h$, $a+c+h$, $b+c+h$ bounded by the respective labels. This follows by cycle decomposition and $t\bar t=xyz$; the conjugation-odd part has zero mean. A rational finite audit constructs the 81-element box through label four, with positive Gram pivots and 3,321 distinct Gram entries. The target means can be computed by the triangular phase average: if $x\sim\mathrm{Beta}(1,2+k)$ and $(A,B,1-A-B)\sim\mathrm{Dir}(1,1,1+k)$ independently, the monomial $x^i(1-x)^j A^u B^v$ has mean
\[
 \frac{i!u!v!(2+k)_j}{(3+k)_{i+j}(3+k)_{u+v}}.
\]
Using the coefficient-wise rational Gram contraction and box backward differences, 35 unordered energy polynomials agree with interpolation after the forced factors are removed. Thirteen are identically zero, the other 22 nonzero. In particular $E_{(1,1,2),0}=6k^2(k-1)^2/[5(k+3)^4]$. For $(4,4,4)$ the sufficient scalar count drops from 17 (unfactored degree bound) to nine, or five vector evaluations. These numbers are not lower bounds on information complexity.

\paragraph{Angular residual.} At $p=3,m=0,k=1/4$, $B_3=2187/2048$, $W_2=0.0125$ per pair, and $W_3=0.03037109375$. All 125 ordered direction entries through four agree with the archived IH59 bank. For the exact three-leg support, $T_3(4)\simeq 8.6761021913\times10^{-4}$ is obtained by subtraction of the exact inside mass. With $w(n)=(n+1)^{-3}$, the uniform bound $w(5)T_3(4)$ and \eqref{eq:weightedtail} through $J=32$ give the first row of Table~\ref{tab:v2caps}. This directional calculation does not by itself bound a degree-resolved physical operator.

\paragraph{Degree-resolved transfer.} We illustrate Theorems~\ref{thm:radial}--\ref{thm:envelopes} and Proposition~\ref{prop:excess} on an archived, source-conditional receiver contract (IH59, not a general physical theorem). The charge-zero radial model has $\alpha=(3,3,3)$, $\beta=(13/4,13/4,13/4)$ and $H=48$. All old radial degree allocations used here are independently reconstructed from the archived directional bank, radial recursion and charge bank. The radial total \eqref{eq:Lrad} is enclosed by directed dyadics: for Gamma shapes $1/4,1/2,3/4$ substitute $t=x^4$, integrate alternating Taylor bounds for $e^{-x^4}$ on $[0,3]$, and enclose the remaining Gamma tail by $2^{-81}$; recurrence supplies the remaining Gamma factors. Upward rounding at 192 bits yields a new charge-zero remaining mass cap, the minimum of the old cap and the upper endpoint of $B_3 L_{\rm rad}-\sum_{H'=0}^{48} E_0[H']$, where $E_0[H']$ are the exact archived charge-zero degree energies. These caps are not claimed to equal the true remaining mass.

For $n\le4$ use the known angular sector energies and radial tails, with their multiplicities. For $5\le n\le J$ the pair shell uses \eqref{eq:pair} and the exact two-leg envelope; the triple shell uses the minimum of $T_3(4)$ and $3j_{3,n}$ times the radial envelope. The inherited receiver weight cap is $w(n)=8/(n+1)^3$ (the factor eight is required). All retained nonzero-charge caps and the common total unprojected mass cap, omitted-charge weight floor $\lambda$, and known finite-degree removals are unchanged. Evaluate \eqref{eq:excess} for $J=5,\ldots,10$; $J=10$ gives the smallest of these six certified upper bounds. No high-angular Gram solve beyond the original bank is needed. The exact fractions are supplied by the companion; decimal displays are rounded, not directed endpoints.

\begin{table}[htbp]
\centering\small
\begin{tabular}{lrrr}
\hline
Quantity (upper bound)& Inherited & New & Reduction (\%)\\\hline
Directional weighted triple tail &$4.016714\,10^{-6}$&$3.062113\,10^{-6}$&23.7657\\
Charge-zero remaining mass &$2.660645\,10^{-5}$&$2.374709\,10^{-5}$&10.7469\\
All-charge weighted remaining mass &$9.842314\,10^{-5}$&$9.756116\,10^{-5}$&0.8758\\\hline
\end{tabular}
\caption{Distinct conditional bounds; the first row is purely angular, without the radial factor or the factor eight. The last two are tied to the archived IH59 normalization.}\label{tab:v2caps}
\end{table}

For independent higher coefficient caps the archived formula, with index $j=33,\ldots,120$, has the form $\mathrm{norm}_j\sqrt{K_j+R_{\rm weighted}q_j^2}+\mathrm{rest}_j$, with $q_j=\prod_{i=0}^{j-1}|(4i+39)/(4i-3)|$. Keeping every other input fixed and taking the minimum with the inherited bound improves 72 even degrees $98,100,\ldots,240$ (degree $2j$). The maximum relative decrease is about $0.27145\%$ at degree 100. This application is conditional on the IH59 cap contract; the derivation of its physical norms, its full signed shell, source identity, density and any sign assertion are outside the new calculation. In particular no native receiver state or physical positivity/negativity is inferred. A charged radial identity was proved above but the native nonzero-charge radial receiver has not been reimplemented.

\paragraph{Reproducibility and relation to prior mathematics.} The companion retains v1, the original directional and receiver artifacts and four development stages. Their exact finite checks number 5,248, 16,685, 29,909 and 17,758 respectively; these are named assertions including hash checks, repeated identities and test cases, not independent experiments. The first bank uses exact rational Gram elimination and two polynomial reconstructions. Charged checks include direct determinant-weight expansions, Gram intersection tests, independent monic Gram--Schmidt and cycle enumeration. Marginal checks compare beta means and Jacobi norms against independent Gram calculations, and the native application reconstructs directed dyadic caps. The stage replays reproduce certificates and logs byte for byte. A subsequent internal re-derivation and separate exact-arithmetic audit tested 735 rectangular beta parameter instances, including 435 with $s\le-1$, using monic Gram--Schmidt in place of Rodrigues differentiation. It also checked 2,940 mixed terminating sums, 90 radial Gram comparisons, and the archived cap reductions (24,687 named assertions in total, including overlapping checks and hashes). This is not independent specialist peer review. The full native physical-shell replay, all historical producers and external verification are not performed here. Four corrected verifier failures in the radial stage are retained in the archive. No speed comparison with alternative methods is claimed.

The complex correlation distribution and its dimension shift are classical \cite{FZ}; bihomogeneous spherical projections and their Jacobi kernels are established \cite{Defant,DLMF}. The scalar marginal sum is the classical Rogers--Dougall identity as detailed above. Defant et al. study operator projection constants involving Jacobi $L^1$ norms, which are not the squared $L^2$ sector masses studied here; the underlying harmonic projection is shared. The invariant factorization and Gram--Schmidt formulas used here are not independent novelty claims. Likewise the degree-compatible simplex basis is a standard multivariate Jacobi construction \cite{DX,GS}, and union bounds, binomial inversion and projection monotonicity are elementary. The proposed synthesis is the forced-zero reconstruction for exact charged sectors, the Hilbert-space transfer of those sectors across dimension, the explicit support-conditioned marginal formula and charge-independent sharp decay order, and their use in certified degree-resolved joint tails. An equivalent prior treatment has not been ruled out. External specialist review and exhaustive priority comparison remain pending.

\section{Computational evidence and limitations of the first version}
The internal development archive contains exact arithmetic audits, not substitutes for the proofs. Earlier stages verify the predicted ranks in 67 small-degree scalar and conditional classes (dimensions 2--4), and compare 23,334 permutation-coset polynomials with direct enumeration for total degree at most eight. The development archive records the precise scopes, negative controls and replay instructions. The first-version archive is retained in the internal companion; any public release of the revised computational companion is a separate decision. The earlier determinant-grid tests absorb the phase into integer powers before integration.

For a check without this absorption, in dimension two fix the second column $z=(z_1,z_2)^{\mathsf T}$ and write
\[
 e_1=a(\bar z_2,-\bar z_1)^{\mathsf T}+b z,\qquad |a|^2+|b|^2=1.
\]
The displayed frame has determinant one, so $D=a$. Under $\mu_k$, $S=|a|^2$ has density $(k+1)S^k$ on $(0,1)$, the phases of $a,b$ are independent uniform, and $z$ is uniform. For powers $a^u\bar a^v b^l\bar b^w$ the phase integral vanishes unless $u-v=m$ and $l=w$. In the matched case its value is
\[
 (k+1)\int_0^1 S^{k+(u+v)/2}(1-S)^l\,\dd S
 =\frac{(k+1)l!}{(k+1+(u+v)/2)_{l+1}}.
\]
Expanding the two entries of $e_1$ and integrating the remaining ordinary monomials in $z$ gives a direct finite formula; the fixed-column case $z=(0,1)^{\mathsf T}$ needs no expansion. A standard-library script in the internal development archive compares this calculation against direct integer determinant-power expansion and rational interpolation. All 11,009 scalar monomials with $0\le d_1\le d_2\le3$, $-3\le m\le3$, and 330 standard conditional monomials with $0\le d_1\le3$ in the same charge range, are tested. At the five rational parameters $-3/4,-1/3,1/5,7/6,11/4$ all 56,695 comparisons agree, including 36,040 odd-charge cases. In addition, 33,479 grid evaluations agree. These are exact finite checks in dimension two, not a general-dimensional independent proof or numerical quadrature.

A separate three-dimensional case study uses frozen degree-46/48 high-column polynomial data from which degree-50/52 triple kernels are formed. Earlier stages reproduce the complete raw coefficient dictionaries (4,100 and 4,436 nonzero entries) and formal ODE-reduced dictionaries (641 and 668). These are frozen-input comparisons, not fresh high-degree source generation or full physical/Haar/radial verification. No runtime superiority over competing methods is claimed. The mathematical statements and proofs in this note are self-contained; the source-specific application is supplementary. The manuscript has not undergone external independent specialist peer review, and exhaustive priority clearance has not been performed.

\section*{Author declarations}
\noindent\textbf{AI assistance.} This work was developed through a human-directed research process with extensive use of OpenAI ChatGPT for mathematical derivation, proof development, literature searches, manuscript drafting and computational verification. Python was used for exact arithmetic checks and replay. The text is primarily AI-generated. The author confirms that the scientific content of this revision is reasonably correct, understands some of its proofs, and approves the mathematical text of this revision for submission. This does not imply independent verification or understanding of every proof. The finite checks and internal AI-assisted reviews do not constitute independent specialist peer review or formal machine-checked proofs.

\medskip
\noindent\textbf{Funding and competing interests.} The author declares no funding and no competing interests for this revision.

\medskip
\noindent\textbf{Data and code availability.} A versioned internal companion with the original source artifacts, exact-arithmetic scripts and replay instructions has been prepared. No public DOI or repository for this revision is asserted; any release of the companion requires a separate rights and availability check.

\appendix
\section{Alternative inclusion proof via Gaussian polar decomposition}\label{app:polar}
Here is a second derivation of the degree bound, sharing the normalization and interpolation arguments but not the Dirichlet phase calculation. Fix $z=e_p^{\rm std}$, let $q=p-1$, lift to a $p\times q$ Gaussian matrix with determinant weight $k$, and split $X=[Y;w]$ with square $Y$ and last row $w$. The row $w$ is standard Gaussian and independent of $Y$. It kills unbalanced coordinate powers and supplies a product of factorials for paired counts $l_j$. For $m\ge0$ let $A$ be the remaining monomial in $Y,\bar Y$, of bidegree $(H+qm,H)$ with $H=\sum_{j<p}(d_j-l_j)$. Negative $m$ follows by conjugation.

Write $Y=W^{1/2}U$, where $W=YY^*$, and $U$ is independent Haar on $U(q)$ by right invariance. With independent matrix variables $B,C$ define
\[
 F(B,C)=\int A(BU,C\bar U)\overline{\det U}^{\,m}\,\dd U.
\]
Haar invariance implies $F(Bg,Cg^{-\mathsf T})=\det(g)^m F(B,C)$ for unitary $g$. Clearing denominators extends this polynomial identity to $GL(q,\C)$ because the unitary group is Zariski dense (analytic continuation along complexified skew-Hermitian one-parameter subgroups, followed by polar decomposition). Taking $g=B^{-1}$ yields $F(B,C)=\det(B)^m F(I,CB^{\mathsf T})$. At $B=W^{1/2}, C=\bar B$, the result is $\det(W)^r Q(W)$ with $Q$ homogeneous of degree $H$. Thus the phase-twisted integral shifts the Gaussian determinant parameter to $K$.

Under the shifted law, the Laplace transform of $W$ is $\det(I+T)^{-(q+K)}$, by the substitution $Y=(I+T)^{-1/2}Y'$. Differentiation (or Gaussian Wick expansion at positive integer shapes and polynomial identity) gives
\[
 \E\prod_{s=1}^{H}W_{a_s b_s}
 =\sum_{\pi\in S_H}(q+K)^{\#\mathrm{cycles}(\pi)}\prod_s\delta_{a_s,b_{\pi(s)}}.
\]
It follows that $\E Q$ is a polynomial of degree at most $H$. Dividing out the independent column radii and incorporating the Gaussian tilt ratio gives
\[
 \frac{G_q(K)}{G_q(k)}\prod_{j<p}\frac{\Gamma(p+k)}{\Gamma(p+K+d_j)}
 =\frac{R_m(k)}{L(x)}.
\]
Unitary covariance gives the bound at arbitrary fixed $z$, and the shifted integer interpolation gives the same rational coefficient assertion. The permutation formula supplies a finite alternative to interpolation; factorial complexity of its direct implementation precludes a general speed claim.

\section{Scalar inclusion by Wishart moments and permutation cosets}\label{app:coset}
This alternative scalar argument uses the classical Wishart entry formula and Jucys--Murphy product (compare \cite{GLM,CDO}, especially Propositions 3--4 of arXiv:1809.10033v2, and \cite{Jucys}). It makes explicit why the largest column degree is removed, and gives a positive-coefficient formula on a particular Gram-monomial class.

Let $T=\sum_jd_j$ and $b=\max_jd_j$. Use an auxiliary order with the largest block first. Let $i=(i_1,\ldots,i_T)$ have $d_j$ occurrences of label $j$, with its first $b$ entries identical. For any word $j'=(j'_1,\ldots,j'_T)$ with the same multiplicities put
\[
 H_{i,j'}(x)=\sum_{\pi\in S_T:\,i\circ\pi=j'}x^{c(\pi)},\qquad c(\pi)=\text{number of cycles of }\pi.
\]
The empty word has $H=1$. For a complex Wishart matrix $W$ of shape $x=p+K$ and scale $I_p$, $H_{i,j'}$ is the expectation of $\prod_s W_{i_sj'_s}$. This follows either by differentiation of $\det(I-A)^{-x}$ or by Wick expansion at integral shapes and polynomial identity. In the scalar Gaussian lift the Gram matrix $W=X^*X$ under tilt $K$ has this Laplace transform, by the substitution $X\mapsto X(I-A)^{-1/2}$ for Hermitian $A$ near zero.

\begin{proposition}[Coset factorization for balanced Gram products]\label{prop:coset}
 For the balanced words above, $H_{i,j'}=(x)_b P_{i,j'}(x)$, with $P_{i,j'}\in\mathbb Z_{\ge0}[x]$ and $\deg P_{i,j'}\le T-b$. In particular, for $G=E^*E$ and $M=D_m\prod_s G_{i_sj'_s}$,
 \begin{equation}\label{eq:coset} I_{k,m}(M)=R_m(k)\,P_{i,j'}(x)/L(x).\end{equation}
 The coefficient assertion is for these Gram products, not for arbitrary signed or complex linear combinations of ambient monomials.
\end{proposition}
\begin{proof}
 Let $H=\{h:i\circ h=i\}$ and $A_H=\sum_{h\in H}h$. It contains $S_b$ on the first $b$ positions. For $J_s=\sum_{a<s}(a\ s)$ put $\Omega_T=\sum_\pi x^{c(\pi)}\pi$. The identity $\Omega_T=\prod_{s=1}^T(x+J_s)$ follows inductively by either making $s$ a singleton cycle or inserting it into an existing cycle. For a representative $g$ with $i\circ g=j'$, the coefficient of $g$ in $A_H\Omega_T$ is $H_{i,j'}$ (the sum over the left coset $Hg$). Since $A_Hh=A_H$ for $h\in S_b$, we have
 \[
 A_H\Omega_T=(x)_b A_H\prod_{s=b+1}^{T}(x+J_s).
 \]
 Here $\sum_{h\in S_b}x^{c(h|_{[b]})}=(x)_b$, with cycles counted on $[b]$. The remaining product has nonnegative integer coefficients in the group basis and degree at most $T-b$. This proves the polynomial assertion. Phase cancellation and division by the Gaussian column radial moments $\prod_j(x)_{d_j}$ gives \eqref{eq:coset}.
\end{proof}
The quotient can be computed without forming permutations individually. Start with weight $1$ on the word $i$ and zero elsewhere. For $s=b+1,\ldots,T$, multiply every weight by $x$ at its original word and add its old weight at each word obtained by exchanging positions $a,s$ for $a<s$. This is the right action on the left cosets $H\backslash S_T$. Summing the final quotient polynomials gives $(x+b)_{T-b}$. For example, at $d=(1,1)$ the diagonal product gives $P=x$ and the crossed product gives $P=1$. The recurrence still has a potentially large word space; no general complexity improvement is claimed.

For completeness this also proves the scalar inclusion for arbitrary ambient tests, not just the Gram-product subclass. For $m\ge0$ average a matched polynomial under left unitary multiplication against the inverse determinant character. With independent variables $B,C$, the polynomial
\[
 F(B,C)=\int_{U(p)} M(UB,\bar U C)\overline{\det U}^{\,m}\,\dd U
\]
satisfies $F(gB,g^{-\mathsf T}C)=\det(g)^mF(B,C)$, first for unitary $g$ and then on $GL(p,\C)$ by the density argument of Appendix~\ref{app:polar}. Setting $g=B^{-1}$ gives $F(B,C)=\det(B)^m F(I,B^{\mathsf T}C)$. Thus on $C=\bar B$ the averaged test is $\det(B)^m Q(B^*B)$, with $Q(W)=F(I,W^{\mathsf T})$. Independent column scalings of $B,C$ show that each monomial of $Q$ has both index multiplicities equal to the residual vector $d$ (apply diagonal scalings to the identity as a polynomial in independent variables). The left-unitary invariance of the tilted Gaussian law permits replacing $M$ by this average inside its twisted integral. Absorb the determinant factor into the tilt and apply the proposition linearly to $Q$. Negative $m$ follows by conjugation. Rationality follows by the shifted integer interpolation of Section 2. The earlier witnesses still prove equality of the image; no new argument for the conditional case is asserted here.


\clearpage\begin{thebibliography}{99}\small\setlength{\itemsep}{2pt}
\bibitem{FZ} P. J. Forrester and J. Zhang, Parametrising correlation matrices, \emph{J. Multivariate Anal.} 178 (2020), 104619. \href{https://doi.org/10.1016/j.jmva.2020.104619}{doi:10.1016/j.jmva.2020.104619}.
\bibitem{CS} B. Collins and P. \'{S}niady, Integration with respect to the Haar measure on unitary, orthogonal and symplectic group, \emph{Commun. Math. Phys.} 264 (2006), 773--795.
\bibitem{BVC} O. Borisenko, S. Voloshyn and V. Chelnokov, SU(N) polynomial integrals and some applications, \emph{Rep. Math. Phys.} 85 (2020), 129--145.
\bibitem{Fischmann} J. Fischmann et al., Induced Ginibre ensemble of random matrices and quantum operations, \emph{J. Phys. A} 45 (2012), 075203.
\bibitem{GLM} P. Graczyk, G. Letac and H. Massam, The complex Wishart distribution and the symmetric group, \emph{Ann. Statist.} 31 (2003), 287--309.
\bibitem{Humphries} P. Humphries, Archimedean newform theory for $\mathrm{GL}_n$, \emph{J. Inst. Math. Jussieu} 24 (2025), 41--116, \href{https://doi.org/10.1017/S1474748024000227}{doi:10.1017/S1474748024000227}.
\bibitem{Lin} B. Lin, Archimedean Godement--Jacquet zeta integrals and test functions, \emph{J. Number Theory} 191 (2018), 396--426.
\bibitem{Ishii} T. Ishii, Godement--Jacquet integrals on $\mathrm{GL}(n,\C)$, \emph{Ramanujan J.} 49 (2019), 129--139. \href{https://doi.org/10.1007/s11139-018-0025-8}{doi:10.1007/s11139-018-0025-8}.
\bibitem{Jucys} A.-A. A. Jucys, Symmetric polynomials and the center of the symmetric group ring, \emph{Rep. Math. Phys.} 5 (1974), 107--112. \href{https://doi.org/10.1016/0034-4877(74)90019-6}{doi:10.1016/0034-4877(74)90019-6}.
\bibitem{CDO} F. D. Cunden, A. Dahlqvist and N. O'Connell, Integer moments of complex Wishart matrices and Hurwitz numbers, \emph{Ann. Inst. Henri Poincar\'e D} 8 (2021), 243--268. \href{https://doi.org/10.4171/AIHPD/103}{doi:10.4171/AIHPD/103}; see also \href{https://arxiv.org/abs/1809.10033v2}{arXiv:1809.10033v2}, pp. 10--11, Propositions 3--4.
\bibitem{Notes} \emph{L-functions for GL(n): Godement--Jacquet and Rankin--Selberg}, online course notes, Proposition 1.7, \url{https://openmaths.org/courses/LG-GLOB/LG-GLOB-04.html} (accessed 5 December 2026; provenance and peer-review status not established).
\bibitem{DLMF} NIST Digital Library of Mathematical Functions, \S\S5.11, 16.4, 18.3, 18.5, \url{https://dlmf.nist.gov/}.
\bibitem{Defant} A. Defant, D. Galicer, M. Mansilla, M. Masty\l o and S. Muro, Ryll--Wojtaszczyk formulas for bihomogeneous polynomials on the sphere, \emph{J. Funct. Anal.} 290 (2026), 111360. \href{https://doi.org/10.1016/j.jfa.2026.111360}{doi:10.1016/j.jfa.2026.111360}.
\bibitem{DX} C. F. Dunkl and Y. Xu, \emph{Orthogonal Polynomials of Several Variables}, 2nd ed., Cambridge University Press, 2014. \href{https://doi.org/10.1017/CBO9781107786134}{doi:10.1017/CBO9781107786134}.
\bibitem{GS} R. C. Griffiths and D. Span\`o, Multivariate Jacobi and Laguerre polynomials, infinite-dimensional extensions, and their probabilistic connections with multivariate Hahn and Meixner polynomials, \emph{Bernoulli} 17 (2011), 1095--1125. \href{https://doi.org/10.3150/10-BEJ305}{doi:10.3150/10-BEJ305}.
\bibitem{SadahiroV1} A. Sadahiro, Sharp rational reconstruction of determinant-weighted complex spherical moments, Hexagon 2612.00544v1 (2026), \url{https://hexagonmath.org/abs/2612.00544v1}.
\end{thebibliography}
\end{document}